\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,booktabs}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={An eight-vertex obstruction to Wagner's forest identity},pdfauthor={Mack Grenfell},pdfsubject={Spanning forests, sums of squares and negative correlation},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ef}{\{e,f\}}
\newcommand{\A}{\mathcal A}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries An eight-vertex obstruction to\\[1pt]Wagner's forest identity\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
Wagner proposed a signed expansion of the Rayleigh difference of
the spanning forest polynomial. We give a simple graph on eight
vertices and eighteen edges for which the expansion is impossible.
Seven coefficient comparisons force an odd cycle of sign reversals.
The same obstruction rules out squared norms with arbitrary vector
coefficients on the prescribed support. Eight vertices are necessary.
The question of pairwise negative correlation for spanning forests remains open.
\par\endgroup

\section{The identity}

Give each edge $g$ of a finite graph $G$ an indeterminate $w_g$.
Write $w^A=\prod_{g\in A}w_g$ and
$F=\sum_A w^A$, summing over all acyclic edge sets, including
the empty set. For distinct marked edges $e,f$ let
\[
   \Delta_{ef}F=(\partial_e F)(\partial_f F)-F\partial_e\partial_f F.
\]
This polynomial is independent of $w_e,w_f$ by multiaffinity.
If a forest is drawn with probability proportional to $w^A$ at
positive weights, the covariance of the two edge indicators is
$-w_e w_f\Delta_{ef}F/F^2$.

Wagner's proposal, stated by Erickson
\cite[Conjecture~2.2]{erickson}, would give $\Delta_{ef}F\ge0$.
For $S\subseteq E(G)\setminus\ef$, let $\A(S)$ consist of forests $A$
avoiding $e,f$ such that $A\cup\ef$ has a unique cycle $C_A$, with
$S\cup\ef\subseteq C_A$. The proposed identity is
\begin{equation}\label{eq:w}
  \Delta_{ef}F=\sum_S w^S
    \left(\sum_{A\in\A(S)} c(S,C_A)\, w^{A\setminus S}\right)^2,
    \qquad c(S,C_A)\in\{-1,1\}.
\end{equation}
Erickson proved the identity for series-parallel graphs
\cite[Theorem~1.2]{erickson} and reported a computation for
every simple graph through seven vertices
\cite[Theorem~5.3.1]{thesis}.

\begin{theorem}\label{thm:main}
There is a simple graph on eight vertices with eighteen edges
and two disjoint marked edges for which \eqref{eq:w} fails.
It still fails if the square is replaced by a squared Euclidean norm
and each $c(S,C_A)$ by an arbitrary real vector $v(S,A)$, even
allowing dependence on the entire forest.
\end{theorem}

In particular $K_8$ fails, since setting other weights to zero
restricts any identity to a subgraph. We give an elementary proof
of the obstruction and a separate reproducible check of the sharp
order. The restriction to the displayed monomial supports is essential
to the argument.

\section{Reading coefficients}

Suppose the squared-norm identity holds. We first show that its
vectors have norm one and depend only on $S$ and $C_A$.
In a coefficient of $(w^R)^2 w^D$, for disjoint $R,D$, all edges
of $R$ must lie in both forests on either side. None can be selected
in $S$. Thus for $R$ a forest we can delete unused edges and
contract $R$, retaining edge labels. In the applications the marked
edges survive as nonloops. A cycle through both markers in a contracted
unicyclic subgraph lifts uniquely, since its passage through each
contracted tree is forced. On the right we keep the original vector
labels under this correspondence.

\topic{Normalization}
For $A\in\A(S)$ choose $R=A\setminus S$ and $D=S$. After
contraction only the cycle on $S\cup\ef$ remains, up to isolated
vertices. Its Rayleigh difference is $\prod_{g\in S}w_g(1+w_g)$,
by subtracting the full-cycle monomial from the product of the
$1+w_g$ over the cycle. This also works for two parallel markers.
The coefficient of $w^S$ is one. On the right both forests must
use all of $S$, giving $\|v(S,A)\|^2=1$.

If $g$ extends $A$ to a larger eligible forest with the same cycle,
use the same $R$ but take $D=S\cup\{g\}$. The extra edge is a bridge
and multiplies the difference by $(1+w_g)^2$. The coefficient gives
$2=2\langle v(S,A),v(S,A\cup\{g\})\rangle$. The unit vectors are equal.
Deleting off-cycle edges one at a time gives the claimed dependence.
We henceforth write $v(S,C)$.

\topic{Suppression}
If a marked edge of weight $z$ is subdivided into a marked edge
of weight $z$ and an ordinary edge of weight $t$, the new forest
polynomial is
\[
       (1+z+t)F\bigl(zt/(1+z+t)\bigr).
\]
Indeed only taking both edges links the two original endpoints.
Writing $F=F_0+zF_1$ shows that the Rayleigh difference with the
other marker is multiplied by $t(1+t)$. Thus the coefficient
linear in $t$ recovers the old difference.
On the right both cycles must pass through the degree-two vertex.
For a linear contribution in $t$ its edge must therefore be
selected in the common set. Suppression is bijective on the terms,
with the vectors still indexed by the expanded cycles and expanded
common set. We may repeat this operation.

\topic{Two adjacent markers}
Suppose $e,f$ form a two-edge path from $A$ to $B$ through a
degree-two vertex. In the graph left after removing that vertex
let $Z$ count all forests and $T$ those linking $A$ to $B$, with
their weights. Then
\[
 F=(1+w_e+w_f)Z+w_e w_f(Z-T),\qquad \Delta_{ef}F=ZT.
\]
Each eligible forest now has a unique $A$--$B$ path, and its
vector can be indexed by that path with the two markers understood.

\section{The cost of reversing a chain}

We use the coefficient in which every ordinary edge in the
remaining graph occurs once. In $ZT$ this counts
partitions into red and blue forests with blue linking $A$ to $B$.
On the right it counts ordered pairs of forests that both link
$A$ to $B$ and cover all ordinary edges. Their common edges must
be precisely the intersection of their two paths. Indeed an
edge in both forests must be selected to occur only once, and a
selected edge must belong to both paths. Each pair contributes
the inner product of its two vectors with this common selection.

\topic{A single detour}
Suppose two distinct paths agree except for a single detour,
with two internally disjoint arms of lengths $p,q\ge1$. Restrict
the graph to their union and the markers. Blue must take the
common tails and one whole arm, and any proper subset of the other.
This gives $2^p+2^q-2$ colourings. On the right, if both paths
use the same arm, the unused arm must be split into two nonempty
parts. These choices contribute $2^p+2^q-4$ by normalization.
The two remaining orders give twice the scalar product for the
distinct paths, which is therefore $+1$. By deletion this comparison
applies inside a larger graph whenever the pair has this form.

\topic{Opposite traversals}
Take four links $Ax,Ay,Bx,By$ and a chain of $k\ge1$ edges
from $x$ to $y$ with fresh internal vertices. The four paths are
\[
 X=AxB,\quad Y=AyB,\quad P=Ax\cdots yB,\quad Q=Ay\cdots xB.
\]
Every distinct pair except $P,Q$ differs by one detour. Write
$s$ for the scalar product for $P,Q$ with the entire chain selected.

If the chain is not all blue, blue must take a short path and
cannot take all four links. This gives six choices per chain
colouring, including the all-red chain. For an all-blue chain,
blue must take just one link at each end. The coefficient on
the left is $6(2^k-1)+4=6\cdot2^k-2$.

On the right, for $X,X$ the two links at $y$ must split between
the forests, and neither forest may take the entire chain. The
same holds with $X,Y$ interchanged. For $P,P$ or $Q,Q$ either
remaining link would close a cycle. For $X,Y$ the chain splits
freely. For a short and a long path, the unused link must go to
the short path. Including both orders gives
\[
\begin{array}{c|ccccc}
 \text{paths}&X,X\text{ or }Y,Y&P,P\text{ or }Q,Q&X,Y&
       \text{short, long}& P,Q\\ \hline
 \text{contribution}&4(2^k-2)&0&2\cdot2^k&8&2s
\end{array}
\]
The sum is $6\cdot2^k+2s$, forcing $s=-1$.

\topic{A marked middle edge}
There is one more comparison. On the complete graph with vertices
$A,B,x,y$ take markers $AB,xy$. For the coefficient of the four
other links, the product of the first derivatives counts two
ordered splittings into perfect matchings. Each forest with one
marker needs two links, one at each endpoint of the other marker.
The subtracted product counts four ways to place one link with
both markers and leave three links to form a tree. Thus the
coefficient is $-2$. On the right the only possibilities are
the two orders of the two disjoint perfect matchings. The
scalar product for the two cycles is again $-1$.

\section{Seven reversals}

The vertices are $u,v,a_0,a_1,b_0,b_1,c_0,c_1$. Mark
$e=uv$ and $f=c_0c_1$, and fix
$S=\{a_0a_1,b_0b_1\}$. A word on $a,b,c$, each used once,
encodes a path from $u$ to $v$. For $a$ traverse $a_0a_1$
in that order, and for $\bar a$ traverse it backwards, with
the same convention for $b,c$. Join successive letters by direct
edges, including connections to $u,v$. Close the path by $e$
and call the resulting cycle $C(w)$. Our graph is the union of
the seven cycles in the following closed walk, whose last word
repeats the first.
\begin{equation}\label{eq:words}
\begin{aligned}
 abc&\longrightarrow \bar b\bar a c
    \longrightarrow \bar b\bar c a
    \longrightarrow cba\\
    &\longrightarrow \bar c ba
    \longrightarrow \bar c\bar b a
    \longrightarrow \bar c\bar b\bar a
    \longrightarrow abc .
\end{aligned}
\end{equation}
There are fourteen distinct connectors in addition to the three
letter edges and $e$. Every step reverses a nonempty interval of
letters and flips the orientations in that interval.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For consecutive words restrict to the union of their cycles.
Take the two common connectors as $R$ and give all other
unmarked edges exponent one. Contract $R$ as in Section~2.
The reversed interval becomes a chain from $x$ to $y$.
The unchanged parts become two tails, ending at $A$ and $B$,
possibly of length zero. The four connectors that changed are
exactly $Ax,Ay,Bx,By$. The marker $e$ closes the route along
the tails.

If $f$ is in the reversed chain, suppress every unmarked
chain edge in series with $f$, and the tails in series with $e$.
This gives the marked middle-edge comparison. If $f$ is on a
tail, suppress every unmarked tail edge in series with $e$
or $f$. The markers then form a two-edge path from $A$ to $B$,
and we have the opposite traversals of Section~3. In both cases
the selection after lifting is exactly $S$. The two original
vectors have inner product $-1$, so each is the negative of
the other. Along \eqref{eq:words} a unit vector therefore equals
its own negative.
\end{proof}

\section{The seven-vertex check}

For completeness we give the sign rule and a finite check of
minimality independent of the earlier computation.
It suffices to consider $K_7$ with adjacent or disjoint markers,
by deletion. Orient $e$ once and for all. Traverse $C$ minus $e$
from its initial to its terminal vertex. On this path select
$S\cup\{f\}$. For each nonempty component of the selection,
use the reference orientation from its smaller endpoint to its
larger endpoint in a fixed numbering of the vertices. Order the
components by their least vertex. Use as $c(S,C)$ the sign of
the permutation in which the traversal encounters these components,
multiplied by $-1$ for each component traversed backwards.

The following exhaustive check uses exact integers. Number
the nineteen unmarked edges from $0$ to $18$ and encode a
subset $D$ by $h(D)=\sum_{i\in D}3^i$. Build four lists $L_J$,
one for each $J\subseteq\ef$. For each subset $D$ append
$h(D)$ to $L_J$ if $D\cup J$ is acyclic. If $D$ is accepted
for both singletons but rejected for the pair, the path between
the ends of $e$ in $D\cup\{f\}$ gives $C_D$ on closing by $e$.
For each subset $S$ of its unmarked edges append the pair
$(h(D\setminus S),c(S,C_D))$ to $B_S$.

Initialize counters $b_0,\ldots,b_{3^{19}-1}$ to zero. All
iterations over pairs below are ordered, including the diagonal
when appropriate.
\begin{align*}
 i\in L_{\{e\}},\ j\in L_{\{f\}}&\quad\Longrightarrow\quad b_{i+j}\gets b_{i+j}+1,\\
 i\in L_\varnothing,\ j\in L_{\ef}&\quad\Longrightarrow\quad b_{i+j}\gets b_{i+j}-1,\\
 (i,r),(j,s)\in B_S&\quad\Longrightarrow\quad b_{i+j+h(S)}\gets b_{i+j+h(S)}-rs.
\end{align*}
No ternary digit exceeds two, so these counters are exactly the
coefficients of the difference between the sides of \eqref{eq:w}.
The check returns the following counts.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Markers & Nonempty $B_S$ & Signed updates & Nonzero counters \\
\midrule
Adjacent & 443 & 110\,579\,408 & 0\\
Disjoint & 793 & 98\,879\,260 & 0\\
\bottomrule
\end{tabular}
\end{center}
The accompanying \texttt{seven.cpp} groups counters by their six
leading digits. The smaller program \texttt{eight.py} checks the
seven negative inner products directly in the original graph.

\noindent{\footnotesize OpenAI Codex developed the arguments and wrote
this preprint under Mack Grenfell's direction. The accompanying finite
checks concern polynomial coefficients. No human verification or peer
review is claimed.}
\end{document}